\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{tikz}
\usetikzlibrary{positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\relu}{\sigma}

\title[Loss barrier modulo permutation]{The loss barrier between two-layer ReLU networks modulo permutation: a two-sided rate and an assignment formula}
\author{Sebastian Senge}
\address{Independent Researcher}
\date{}

\begin{document}

\begin{abstract}
We study the straight segment between two global minima of a two-layer ReLU student network that fits a teacher made of ReLU units on orthonormal directions, with inputs uniform on the unit sphere. For any two minima and any permutation of the hidden units, the largest loss on the segment is between $0.0043\,S_\pi^2/d$ and $0.41\,S_\pi^2/d$, where $d$ is the input dimension and $S_\pi$ is the total of the smaller masses over the matched pairs of neurons of different type. Minimizing over permutations, the barrier modulo permutation is therefore determined up to a constant factor by the value of a linear assignment problem, which can be computed in polynomial time. For random minima in which the numbers of neurons per type are $1$ plus a multinomial vector and the masses of each type are uniform on the simplex, the expected barrier, measured against the loss of the zero network, is between two absolute constants times $(M/m)^2$ for all $m\ge2M$, where $M$ is the teacher width and $m$ the student width. For every $m\ge 2M$ there are also pairs of minima whose barrier is at least a fixed fraction of the loss of the zero network for every permutation. The three statements are proved in full in the text. They are also proved in Lean with the standard axioms only, with weaker constants and without the statement on polynomial time.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}
Two networks that compute the same function can have different parameters. In a two-layer network the hidden units can be permuted without changing the function. Hence the straight segment between the parameters of two trained networks $W$ and $W'$ depends on a permutation $\pi$ of the hidden units of $W'$: the segment from $W$ to $\pi W'$ is a different path in parameter space for every $\pi$. The loss along this segment is zero at both ends. Its largest value is the barrier for $\pi$, and the smallest barrier over all permutations is the barrier modulo permutation. A small barrier modulo permutation means that the two networks can be joined, after a relabelling of the hidden units, by a straight path on which the loss stays small.

How this barrier depends on the width of the network is a basic question for this notion of connectivity. We study it in the teacher-student model of \cite{zlw}: the inputs are uniform on the unit sphere of $\R^d$, the teacher is a sum of $M$ ReLU units on orthonormal directions, and the student has $m\ge M$ hidden ReLU units. The global minima of this model are known exactly (Section~\ref{sec:setting}), so that the loss along the segment between two of them can be computed in closed form, and the barrier can be studied for a given pair of minima instead of for a given training procedure.

\subsection{Previous best bound}
In \cite{zlw} a distribution of global minima is assumed (its Assumption 3, restated in Section~\ref{sec:setting}), and an upper bound $O(m^{-1/2})$ is derived under this distribution for the barrier after the permutation of its Algorithm~1 (its Theorem 6), with the additional approximation (its equation (10)) that the mass of the matched neurons has the same value for every type and for both minima. The loss there has no factor $\tfrac12$, which doubles every barrier and changes no order. To our knowledge this is the best bound on the barrier modulo permutation in this model.
 Table~\ref{tab:compare} compares it with the statements proved here.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{p{0.30\textwidth}|p{0.27\textwidth}|p{0.33\textwidth}}
 & Previous best bound \cite{zlw} & This paper\\\hline
Order of the barrier in the width $m$, for a fixed teacher & upper bound $O(m^{-1/2})$ & expected barrier of order $m^{-2}$, with matching upper and lower bound (Theorem~\ref{thm:rate})\\
Matched share of the mass & the same value for every type and for both minima (additional approximation, equation (10) of \cite{zlw}) & no approximation beyond the assumed distribution\\
Pairs of minima covered & the assumed distribution & every pair of minima and every permutation (Theorem~\ref{thm:two}), and the assumed distribution (Theorem~\ref{thm:rate})\\
Value of the barrier modulo permutation & & up to a constant factor, the value of an assignment problem (Theorem~\ref{thm:two})
\end{tabular}
\caption{Comparison with the bound of \cite{zlw} in the same model. An empty cell means that the item is not part of that bound as we quote it.}\label{tab:compare}
\end{table}

\subsection{Results}
The setting is fixed in Section~\ref{sec:setting}. The input $x$ is uniform on the unit sphere of $\R^d$, the teacher is $f^*(x)=\sum_{j\le M}\relu(x_j)$ with $\relu=\max(\cdot,0)$ and $2\le M\le d$, the student of width $m\ge M$ is $f_W(x)=\sum_{i\le m}\relu(w_i\cdot x)$, and $L(W)=\tfrac12\E(f_W-f^*)^2$. A global minimum has in every row either a multiple $r\,e_j$ of a teacher direction $e_j$ with a type $j\le M$ and a mass $r>0$, or the zero vector, and the masses of each type add up to $1$. For two global minima $W,W'$ and a permutation $\pi$ of the hidden units,
\[
 B_\pi=\sup_{0\le\lambda\le1}L\big(\lambda W+(1-\lambda)\pi W'\big),\qquad B=\min_\pi B_\pi .
\]
The natural scale is the loss of the zero network $L_0=\tfrac12\E (f^*)^2$, which lies between $M^2/(4\pi d)$ and $M^2/(4d)$ (Lemma~\ref{lem:L0}). For a permutation $\pi$ let
\[
 S_\pi=\sum_{p}\min(r_p,s_p),\qquad S=\min_\pi S_\pi,
\]
where the sum is over the pairs $p$ of neurons matched by $\pi$ whose two neurons have different types, and $r_p,s_p$ are the masses of the two neurons (a zero neuron has mass $0$).

\begin{theorem}[Any two global minima, any permutation]\label{thm:two}
For all global minima $W,W'$ and every permutation $\pi$,
\[
 0.0043\,\frac{S_\pi^2}{d}\le B_\pi\le 0.41\,\frac{S_\pi^2}{d},\qquad\text{hence}\qquad 0.0043\,\frac{S^2}{d}\le B\le 0.41\,\frac{S^2}{d}.
\]
The number $S$ is the value of a linear assignment problem. Hence the barrier modulo permutation can be computed up to a constant factor in polynomial time, and so can a permutation that attains it up to this factor.
\end{theorem}

For the random minima we use the distribution of Assumption~3 of \cite{zlw}: the numbers of neurons per type are $1$ plus a multinomial vector with $m-M$ trials and equal probabilities, and the masses of each type are uniform on the simplex. We take the masses of different types independent given the counts, as in the sampler of Appendix~B.1 of \cite{zlw}, and the two minima independent, as in its Appendix~A.1.

\begin{theorem}[Rate]\label{thm:rate}
Under this distribution there are absolute constants $0<c<C$ such that for all $m\ge 2M$
\[
 c\Big(\frac Mm\Big)^2\le\frac{\E B}{L_0}\le C\Big(\frac Mm\Big)^2,
\]
and the upper bound holds for all $m\ge M$. For a fixed teacher the expected barrier is therefore of order $m^{-2}$, and no permutation does better.
\end{theorem}

Theorem~\ref{thm:rate} covers the distribution of minima assumed in \cite{zlw}. It is a statement about that distribution and not about a training algorithm.

\begin{theorem}[Width alone is not enough]\label{thm:large}
For all $m\ge 2M$ there are two global minima with $B\ge c'L_0$ for an absolute constant $c'>0$.
\end{theorem}

So the decay in Theorem~\ref{thm:rate} is a property of typical minima and not of all of them. The proofs give $c'=0.0002$, $c=9\cdot10^{-8}$ and $C=2.4\cdot 10^{4}$. These constants are far from sharp. All three theorems are also proved in Lean, with weaker constants (Section~\ref{sec:lean}).

\subsection{Organization}
Section~\ref{sec:setting} fixes the setting and the notation and proves three elementary facts. Section~\ref{sec:path} derives the loss along the segment in closed form and proves Theorem~\ref{thm:two}. Section~\ref{sec:assign} gives an upper and a lower bound on the assignment value $S$. Theorem~\ref{thm:rate} is proved in Section~\ref{sec:rate} and Theorem~\ref{thm:large} in Section~\ref{sec:large}. Sections~\ref{sec:lean} and~\ref{sec:num} describe the Lean formalization and a numerical check, and Section~\ref{sec:limits} states the scope and the limits.

\section{Setting and notation}\label{sec:setting}

\subsection{The model}
Let $d\ge2$ and $2\le M\le d$. The input $x$ is uniform on the unit sphere $\mathbb S^{d-1}\subset\R^d$. Write $\relu(t)=\max(t,0)$ and let $e_1,\dots,e_d$ be the standard basis. The teacher is
\[
 f^*(x)=\sum_{j=1}^{M}\relu(x_j).
\]
A student with $m\ge M$ hidden units and weight matrix $W\in\R^{m\times d}$ with rows $w_1,\dots,w_m$ computes $f_W(x)=\sum_{i=1}^m\relu(w_i\cdot x)$, and
\[
 L(W)=\tfrac12\,\E\,(f_W(x)-f^*(x))^2 .
\]
We use $\relu(\lambda t)=\lambda\relu(t)$ for $\lambda\ge0$ throughout.

\subsection{Global minima}
Call a matrix $W\in\R^{m\times d}$ a \emph{minimum} if every row is either zero or equal to $r\,e_j$ with a type $j\in\{1,\dots,M\}$ and a mass $r>0$, and if for every type $j$ the masses of the rows of type $j$ add up to $1$. Such a matrix has $f_W=f^*$: collecting the rows of type $j$ gives $f_W(x)=\sum_j(\sum_{i:\text{ type }j}r_i)\relu(x_j)=f^*(x)$. Hence $L(W)=0$, and since $L\ge0$ it is a global minimum. Lemma~2 of \cite{zlw}, taken there from earlier work, says that these are all the global minima. The proofs in this paper use only that the matrices of this form are global minima, that is, that they have loss $0$; the statements are about matrices of this form.

It is convenient to describe a minimum by a type $\tau_i\in\{1,\dots,M\}$ and a mass $r_i\ge0$ for every row $i$, so that $w_i=r_ie_{\tau_i}$ and $\sum_{i:\tau_i=j}r_i=1$ for every $j$. A \emph{zero neuron} is a row with $r_i=0$; its type is arbitrary and plays no role in any quantity below, because every quantity depends on a neuron only through its mass when the mass is $0$.

For a permutation $\pi$ of $\{1,\dots,m\}$ the matrix $\pi W'$ has rows $(\pi W')_i=w'_{\pi(i)}$. It computes the same function as $W'$, and it is again a minimum. For two minima $W,W'$ put
\[
 B_\pi=\sup_{0\le\lambda\le1}L\big(\lambda W+(1-\lambda)\pi W'\big),\qquad B=\min_\pi B_\pi,
\]
the barrier for $\pi$ and the barrier modulo permutation.

\subsection{The distribution of minima}
The distribution is that of \cite[Assumption 3]{zlw}, with the independence used in Appendices A.1 and B.1 there, and is as follows. Let $N=m-M$. The numbers $k_1,\dots,k_M$ of neurons of the types $1,\dots,M$ are $k_j=1+\nu_j$ with $(\nu_1,\dots,\nu_M)$ multinomial with $N$ trials and equal probabilities $1/M$. Given the counts, the masses of the $k_j$ neurons of type $j$ are uniform on the simplex $\{y\in[0,\infty)^{k_j}:\sum y=1\}$, independently for the different types. The second minimum is drawn in the same way, independently of the first. The uniform distribution on the simplex is the normalized Lebesgue measure in the coordinates $(y_1,\dots,y_{k_j-1})$. Under this distribution there are no zero neurons and no type is absent. Which neuron carries which type does not matter, since $B$ is a minimum over all permutations.

\subsection{Notation}
The following symbols are used throughout.
\begin{itemize}
\item Expectation and probability are $\E$ and $\P$, and $\ind_A$ is the indicator of the event $A$.
\item Row $i$ of $W$ has type $\tau_i$ and mass $r_i$, and row $i$ of $W'$ has type $u_i$ and mass $s_i$. Then $\pi W'$ has type $u_{\pi(i)}$ and mass $s_{\pi(i)}$ in row $i$. The permutation $\pi$ \emph{matches} the neuron $i$ of $W$ with the neuron $i$ of $\pi W'$, which is the neuron $\pi(i)$ of $W'$; the two form the pair $i$.
\item The cost of $\pi$ is $S_\pi=\sum_{i:\,\tau_i\ne u_{\pi(i)}}\min(r_i,s_{\pi(i)})$, and $S=\min_\pi S_\pi$ (zero neurons contribute $\min(0,\cdot)=0$).
\item When there are no zero neurons, $k_j$ and $k'_j$ are the numbers of neurons of type $j$ in $W$ and $W'$, and $n=\tfrac12\sum_j|k_j-k'_j|$.
\item We put $\kappa=m/M$, $N=m-M$ and $p=1/M$, so that $Np=\kappa-1$.
\item The loss of the zero network is $L_0=L(0)=\tfrac12\E(f^*)^2$.
\end{itemize}
Further symbols are introduced where they are needed and are local to the section.

\subsection{Three elementary facts}

\begin{lemma}[A Hölder inequality]\label{lem:holder}
For every random variable $Y\ge0$ with $\E Y^4<\infty$, $(\E Y^2)^{3/2}\le\E Y\cdot(\E Y^4)^{1/2}$. Hence $\E Y\ge(\E Y^2)^{3/2}(\E Y^4)^{-1/2}$ if $\E Y^4>0$.
\end{lemma}
\begin{proof}
Hölder's inequality with the exponents $3/2$ and $3$ applied to $Y^{2/3}$ and $Y^{4/3}$ gives $\E Y^2=\E[Y^{2/3}Y^{4/3}]\le(\E[(Y^{2/3})^{3/2}])^{2/3}(\E[(Y^{4/3})^3])^{1/3}=(\E Y)^{2/3}(\E Y^4)^{1/3}$. Raising to the power $3/2$ gives the claim.
\end{proof}

\begin{lemma}[Two coordinates of a uniform point of the sphere]\label{lem:plane}
Let $x$ be uniform on $\mathbb S^{d-1}$ with $d\ge2$, and let $j\ne l$. Write $(x_j,x_l)=\rho(\cos\theta,\sin\theta)$ with $\rho\ge0$ and $\theta\in[0,2\pi)$. Then $\theta$ is uniform on $[0,2\pi)$ and independent of $\rho$, and
\[
 \E\rho^2=\frac2d,\qquad\E\rho^4=\frac{8}{d(d+2)},\qquad\E\rho\ge d^{-1/2}.
\]
Moreover $\E x_j^2=1/d$.
\end{lemma}
\begin{proof}
Let $g=(g_1,\dots,g_d)$ be a standard Gaussian vector. Then $x=g/|g|$ is uniform on the sphere and independent of $|g|$ (the density of $g$ is invariant under rotations, so in polar coordinates it is a product of a function of $|g|$ and the uniform law on the sphere). Write $(g_j,g_l)=R(\cos\Theta,\sin\Theta)$ with $R^2=g_j^2+g_l^2$. The density of $(g_j,g_l)$ is invariant under rotations of the plane, so $\Theta$ is uniform on $[0,2\pi)$ and independent of $R$. Also $(g_j,g_l)$ is independent of the other coordinates, so $\Theta$ is independent of $(R,|g|)$, because $|g|^2=R^2+\sum_{i\ne j,l}g_i^2$. Now $(x_j,x_l)=(R/|g|)(\cos\Theta,\sin\Theta)$, so $\theta=\Theta$ and $\rho=R/|g|$, which is a function of $(R,|g|)$. This shows the independence of $\theta$ and $\rho$.

Since $x$ is independent of $|g|$, $\E R^{2q}=\E[|g|^{2q}\rho^{2q}]=\E|g|^{2q}\,\E\rho^{2q}$. Here $R^2$ is exponential with mean $2$, so $\E R^2=2$ and $\E R^4=2\cdot 2^2=8$. Also $|g|^2$ has mean $d$ and variance $2d$, so $\E|g|^2=d$ and $\E|g|^4=2d+d^2=d(d+2)$. Hence $\E\rho^2=2/d$ and $\E\rho^4=8/(d(d+2))$. Lemma~\ref{lem:holder} gives
\[
 \E\rho\ge\Big(\frac2d\Big)^{3/2}\Big(\frac{8}{d(d+2)}\Big)^{-1/2}=\frac{2^{3/2}d^{-3/2}\,d^{1/2}(d+2)^{1/2}}{2^{3/2}}=\frac{\sqrt{d+2}}{d}\ge d^{-1/2}.
\]
Finally $\sum_jx_j^2=1$ and the coordinates have the same law, so $\E x_j^2=1/d$.
\end{proof}

\begin{lemma}[The loss of the zero network]\label{lem:L0}
One has $L_0=\dfrac{M}{4d}+\dfrac{M(M-1)}{4\pi d}$. In particular $\dfrac{M^2}{4\pi d}\le L_0\le\dfrac{M^2}{4d}$.
\end{lemma}
\begin{proof}
We have $\E(f^*)^2=\sum_j\E\relu(x_j)^2+\sum_{j\ne l}\E[\relu(x_j)\relu(x_l)]$. For the first sum, $\relu(x_j)^2=x_j^2\ind_{x_j>0}$, and $x_j$ is symmetric, so $\E\relu(x_j)^2=\tfrac12\E x_j^2=1/(2d)$ by Lemma~\ref{lem:plane}. For $j\ne l$ write $(x_j,x_l)=\rho(\cos\theta,\sin\theta)$; then $\relu(x_j)\relu(x_l)=\rho^2\cos\theta\sin\theta\,\ind_{\{\cos\theta>0,\sin\theta>0\}}$, and by independence
\[
 \E[\relu(x_j)\relu(x_l)]=\E\rho^2\cdot\frac1{2\pi}\int_0^{\pi/2}\cos\theta\sin\theta\,d\theta=\frac2d\cdot\frac1{2\pi}\cdot\frac12=\frac1{2\pi d}.
\]
So $\E(f^*)^2=M/(2d)+M(M-1)/(2\pi d)$, which gives the formula. For the bounds, $1/(4d)\ge 1/(4\pi d)$ gives $L_0\ge M^2/(4\pi d)$, and $1/(4\pi d)\le1/(4d)$ gives $L_0\le M^2/(4d)$.
\end{proof}

\section{The path formula and Theorem~\ref{thm:two}}\label{sec:path}

\subsection{The loss along the segment in closed form}
Both endpoints of the segment compute $f^*$, and the function computed by an interpolated matrix differs from $f^*$ by a sum of nonnegative terms, one for every pair of matched neurons.

\begin{lemma}[An identity for the ReLU]\label{lem:ident}
For real $a,b$: $\relu(a)+\relu(b)-\relu(a+b)=\min(|a|,|b|)$ if $ab<0$, and $=0$ if $ab\ge0$.
\end{lemma}
\begin{proof}
If $a,b\ge0$ then $\relu(a)+\relu(b)=a+b=\relu(a+b)$. If $a,b\le0$ then all three terms are $0$. This covers $ab\ge0$. Let $ab<0$; by symmetry in $a$ and $b$ let $a>0>b$. Then $\relu(a)+\relu(b)=a$. If $a+b\ge0$, then $\relu(a+b)=a+b$, the left side is $-b=|b|$, and $|b|\le a=|a|$. If $a+b<0$, then $\relu(a+b)=0$, the left side is $a=|a|$, and $|a|<|b|$. In both cases the left side is $\min(|a|,|b|)$.
\end{proof}

\begin{lemma}[Path formula]\label{lem:path}
Let $W,V$ be minima, with types and masses $(\tau_i,r_i)$ and $(u_i,s_i)$ in row $i$. For $\lambda\in[0,1]$ and $x\in\mathbb S^{d-1}$,
\begin{gather*}
 f^*(x)-f_{\lambda W+(1-\lambda)V}(x)=\sum_{i=1}^m h_i(x),\\
 h_i(x)=\min\big(\lambda r_i|x_{\tau_i}|,(1-\lambda)s_i|x_{u_i}|\big)\,\ind_{\{\tau_i\ne u_i,\;x_{\tau_i}x_{u_i}<0\}}\ge0 .
\end{gather*}
\end{lemma}
\begin{proof}
Since $f_W=f_V=f^*$ and $\relu$ is positively homogeneous, $f^*(x)=\lambda f_W(x)+(1-\lambda)f_V(x)=\sum_i[\relu(\lambda r_ix_{\tau_i})+\relu((1-\lambda)s_ix_{u_i})]$. Row $i$ of $\lambda W+(1-\lambda)V$ is $\lambda r_ie_{\tau_i}+(1-\lambda)s_ie_{u_i}$, so $f_{\lambda W+(1-\lambda)V}(x)=\sum_i\relu(a_i+b_i)$ with $a_i=\lambda r_ix_{\tau_i}$ and $b_i=(1-\lambda)s_ix_{u_i}$. Hence $f^*-f_{\lambda W+(1-\lambda)V}=\sum_ih_i$ with $h_i=\relu(a_i)+\relu(b_i)-\relu(a_i+b_i)$, and by Lemma~\ref{lem:ident} $h_i=\min(|a_i|,|b_i|)\ind_{\{a_ib_i<0\}}$. We identify this with the stated form.

If $\tau_i=u_i$, then $a_ib_i=\lambda(1-\lambda)r_is_ix_{\tau_i}^2\ge0$, so $h_i=0$. If $r_i=0$ or $s_i=0$ (a zero neuron), or $\lambda\in\{0,1\}$, then $a_i=0$ or $b_i=0$, so $h_i=0$, and the stated expression is also $0$ because its minimum contains the factor $0$. Otherwise $\tau_i\ne u_i$, $\lambda r_i>0$ and $(1-\lambda)s_i>0$, and $a_ib_i<0$ holds if and only if $x_{\tau_i}x_{u_i}<0$; then $\min(|a_i|,|b_i|)=\min(\lambda r_i|x_{\tau_i}|,(1-\lambda)s_i|x_{u_i}|)$.
\end{proof}

\begin{lemma}[One pair]\label{lem:pair}
Let $j\ne l$, $a,b\ge0$, $c=\min(a,b)$ and $g=\min(a|x_j|,b|x_l|)\,\ind_{\{x_jx_l<0\}}$, with $x$ uniform on $\mathbb S^{d-1}$. Then
\[
 \E g\ge c\,d^{-1/2}\,\frac{2-\sqrt2}{\pi},\qquad\E g^2\le c^2\,\frac{1/2+1/\pi}{d}.
\]
\end{lemma}
\begin{proof}
Write $(x_j,x_l)=\rho(\cos\theta,\sin\theta)$ as in Lemma~\ref{lem:plane}, so that
\[
 g=\rho\,\min(a|\cos\theta|,b|\sin\theta|)\,\ind_{\{\cos\theta\sin\theta<0\}}.
\]
For every $\theta$, $\min(a|\cos\theta|,b|\sin\theta|)\ge c\min(|\cos\theta|,|\sin\theta|)$, since $a\ge c$ and $b\ge c$. Also $\min(a|\cos\theta|,b|\sin\theta|)\le c\max(|\cos\theta|,|\sin\theta|)$: if $a\le b$ the left side is at most $a|\cos\theta|\le c\max(|\cos\theta|,|\sin\theta|)$, and if $b<a$ it is at most $b|\sin\theta|\le c\max(|\cos\theta|,|\sin\theta|)$.

The set $\{\cos\theta\sin\theta<0\}$ is $(\pi/2,\pi)\cup(3\pi/2,2\pi)$. The substitutions $\theta\mapsto\pi-\theta$ and $\theta\mapsto2\pi-\theta$ map these two intervals onto $(0,\pi/2)$ and preserve both $|\cos\theta|$ and $|\sin\theta|$. Hence for a function $\varphi$ of $(|\cos\theta|,|\sin\theta|)$, with $\theta$ uniform on $[0,2\pi)$,
\begin{multline*}
 \E\big[\varphi\,\ind_{\{\cos\theta\sin\theta<0\}}\big]=\frac1{2\pi}\cdot2\int_0^{\pi/2}\varphi(\cos\theta,\sin\theta)\,d\theta\\=\frac1\pi\int_0^{\pi/2}\varphi(\cos\theta,\sin\theta)\,d\theta .
\end{multline*}
For $\varphi=\min(|\cos\theta|,|\sin\theta|)$ the integrand is $\sin\theta$ on $[0,\pi/4]$ and $\cos\theta$ on $[\pi/4,\pi/2]$, and by the symmetry $\theta\mapsto\pi/2-\theta$ the integral over $[0,\pi/2]$ is $2\int_0^{\pi/4}\sin\theta\,d\theta=2(1-\tfrac{\sqrt2}2)=2-\sqrt2$. For $\varphi=\max(|\cos\theta|,|\sin\theta|)^2$ the integrand is $\cos^2\theta$ on $[0,\pi/4]$ and $\sin^2\theta$ on $[\pi/4,\pi/2]$, so the integral is $2\int_0^{\pi/4}\cos^2\theta\,d\theta=2\big[\tfrac\theta2+\tfrac{\sin2\theta}4\big]_0^{\pi/4}=\tfrac\pi4+\tfrac12$.

Since $\rho$ and $\theta$ are independent, $\E g\ge c\,\E\rho\cdot\frac{2-\sqrt2}{\pi}\ge c\,d^{-1/2}\frac{2-\sqrt2}\pi$ by Lemma~\ref{lem:plane}, and $\E g^2\le c^2\,\E\rho^2\cdot\frac1\pi\big(\frac\pi4+\frac12\big)=c^2\cdot\frac2d\big(\frac14+\frac1{2\pi}\big)=c^2\,\frac{1/2+1/\pi}d$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:two}}
Fix minima $W,W'$ and a permutation $\pi$. Put $V=\pi W'$; it is a minimum with type $u_{\pi(i)}$ and mass $s_{\pi(i)}$ in row $i$. In this proof write $u_i^\pi=u_{\pi(i)}$ and $s_i^\pi=s_{\pi(i)}$. For $\lambda\in[0,1]$ put
\[
 \mu_i=\min(\lambda r_i,(1-\lambda)s_i^\pi)\,\ind_{\{\tau_i\ne u_i^\pi\}},\qquad T_\lambda=\sum_i\mu_i,
\]
and write $P_\lambda=\lambda W+(1-\lambda)V$. Then $S_\pi=\sum_i\ind_{\{\tau_i\ne u_i^\pi\}}\min(r_i,s_i^\pi)$.

\emph{Lower bound for the loss.} By Lemma~\ref{lem:path}, $L(P_\lambda)=\tfrac12\E(\sum_ih_i)^2$. By Jensen's inequality $\E(\sum_ih_i)^2\ge(\sum_i\E h_i)^2$. If $\tau_i=u_i^\pi$ then $h_i=0=\mu_i$. If $\tau_i\ne u_i^\pi$, Lemma~\ref{lem:pair} with $j=\tau_i$, $l=u_i^\pi$, $a=\lambda r_i$, $b=(1-\lambda)s_i^\pi$ gives $\E h_i\ge\mu_id^{-1/2}(2-\sqrt2)/\pi$. Hence
\[
 L(P_\lambda)\ge\frac12\Big(\frac{2-\sqrt2}\pi\Big)^2\frac{T_\lambda^2}d\ge0.0173\,\frac{T_\lambda^2}d,
\]
because $\tfrac12((2-\sqrt2)/\pi)^2=0.017384\ldots$

\emph{Upper bound for the loss.} By the triangle inequality in $L^2$, $(\E(\sum_ih_i)^2)^{1/2}\le\sum_i(\E h_i^2)^{1/2}$, and $(\E h_i^2)^{1/2}\le\mu_i\big((1/2+1/\pi)/d\big)^{1/2}$ by Lemma~\ref{lem:pair} (for $\tau_i=u_i^\pi$ both sides are $0$). Hence
\[
 L(P_\lambda)\le\frac12\Big(\frac12+\frac1\pi\Big)\frac{T_\lambda^2}d\le0.41\,\frac{T_\lambda^2}d,
\]
because $\tfrac12(\tfrac12+\tfrac1\pi)=0.40915\ldots$

\emph{The range of $T_\lambda$.} For every $\lambda$, $\min(\lambda r_i,(1-\lambda)s_i^\pi)\le\min(r_i,s_i^\pi)$, so $T_\lambda\le S_\pi$. For $\lambda=\tfrac12$, $\mu_i=\tfrac12\min(r_i,s_i^\pi)\ind_{\{\tau_i\ne u_i^\pi\}}$ and $T_{1/2}=S_\pi/2$.

\emph{Conclusion.} The upper bound for the loss and $T_\lambda\le S_\pi$ give $B_\pi=\sup_\lambda L(P_\lambda)\le0.41\,S_\pi^2/d$. The lower bound at $\lambda=\tfrac12$ gives $B_\pi\ge L(P_{1/2})\ge0.0173\,(S_\pi/2)^2/d=0.004325\,S_\pi^2/d\ge0.0043\,S_\pi^2/d$. Since $S\le S_\pi$ for every $\pi$, $B=\min_\pi B_\pi\ge0.0043\,S^2/d$; and if $\pi^*$ attains $S=S_{\pi^*}$, then $B\le B_{\pi^*}\le0.41\,S^2/d$.

\emph{Computation.} Let $c(i,i')=0$ if $\tau_i=u_{i'}$ and $c(i,i')=\min(r_i,s_{i'})$ otherwise. Then $S_\pi=\sum_ic(i,\pi(i))$, so $S=\min_\pi\sum_ic(i,\pi(i))$ is the value of the linear assignment problem with the $m\times m$ cost matrix $c$, and an optimal assignment is a permutation $\pi^*$ with $S_{\pi^*}=S$. Both are found exactly in $O(m^3)$ arithmetic operations by the Hungarian algorithm, from the types and masses of the two minima. Since $0.0043\,S^2/d\le B\le0.41\,S^2/d$, the number $S^2/d$ determines $B$ up to the factor $0.41/0.0043<95.4$, and the permutation $\pi^*$ satisfies $B_{\pi^*}\le0.41\,S^2/d\le(0.41/0.0043)\,B<95.4\,B$. \qed

\section{Two bounds on the assignment value}\label{sec:assign}

In this section $W$ and $W'$ are minima \emph{without zero neurons}. Every type occurs in each of them, because the masses of a type add up to $1$, so $k_j\ge1$ and $k'_j\ge1$ for every $j$, and $\sum_jk_j=\sum_jk'_j=m$. Put
\[
 n=\tfrac12\sum_j|k_j-k'_j|=\sum_j(k_j-k'_j)^+=\sum_j(k'_j-k_j)^+ .
\]
The last two equalities hold because $\sum_j(k_j-k'_j)=0$, so that the positive parts and the negative parts of the differences have the same sum, and the two sums add up to $\sum_j|k_j-k'_j|$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\tikzset{neu/.style={circle,draw,minimum size=6mm,inner sep=0pt}}
\node at (0,3.9) {$W$};
\node at (7,3.9) {$\pi W'$};
\foreach \y/\t/\r in {3/1/0.6,2/1/0.4,1/2/1,0/3/1}{
  \node[neu] (a\y) at (0,\y) {\t};
  \node[left=2mm of a\y] {mass $\r$};
}
\foreach \y/\t/\r in {3/1/1,2/2/0.3,1/2/0.7,0/3/1}{
  \node[neu] (b\y) at (7,\y) {\t};
  \node[right=2mm of b\y] {mass $\r$};
}
\draw (a3) -- node[above] {cost $0$} (b3);
\draw[dashed,very thick] (a2) -- node[above] {cost $\min(0.4,0.3)=0.3$} (b2);
\draw (a1) -- node[above] {cost $0$} (b1);
\draw (a0) -- node[above] {cost $0$} (b0);
\end{tikzpicture}
\caption{Two minima with $M=3$ and $m=4$, and a permutation $\pi$ that matches the neurons in the same row. The number in a circle is the type. The three pairs of equal type (solid) cost nothing. The pair of different type (dashed) costs the smaller of its two masses, so $S_\pi=0.3$. Here $k=(2,1,1)$, $k'=(1,2,1)$, $n=1$, and $0.3$ is the smallest of the $2m=8$ masses, so by Proposition~\ref{prop:lower} no permutation has a smaller value and $S=0.3$.}\label{fig:match}
\end{figure}

\begin{proposition}[Upper bound]\label{prop:upper}
For every type $j$ let $U_j$ be the sum of the $(k_j-k'_j)^+$ smallest masses among the neurons of type $j$ of $W$ (and $U_j=0$ if $k_j\le k'_j$). Then $S\le\sum_jU_j$.
\end{proposition}
\begin{proof}
We construct a permutation $\pi$ with $S_\pi\le\sum_jU_j$. For every type $j$ choose in $W$ a set $G_j$ of $\min(k_j,k'_j)$ neurons of type $j$: all of them if $k_j\le k'_j$, and if $k_j>k'_j$ all except the $k_j-k'_j$ of smallest mass. Choose in $W'$ a set $G'_j$ of $\min(k_j,k'_j)$ neurons of type $j$ (arbitrary ones). Match $G_j$ with $G'_j$ by an arbitrary bijection; these pairs have equal types. Let $A$ be the set of neurons of $W$ outside all $G_j$ and $A'$ the set of neurons of $W'$ outside all $G'_j$. Then $|A|=\sum_j(k_j-k'_j)^+=n$ and $|A'|=\sum_j(k'_j-k_j)^+=n$. Match $A$ with $A'$ by an arbitrary bijection. Together this is a bijection from the neurons of $W$ to those of $W'$, that is, a permutation $\pi$.

A neuron of $A$ has some type $j$ with $k_j>k'_j$ (only such types leave neurons outside $G_j$), and a neuron of $A'$ has some type $l$ with $k'_l>k_l$. A type cannot satisfy both inequalities, so $j\ne l$: the surplus of $W$ meets the surplus of $W'$ only in pairs of different types. The pairs inside the sets $G_j$ have equal types and contribute $0$ to $S_\pi$. Each pair between $A$ and $A'$ contributes the smaller of its two masses, which is at most the mass $r_i$ of its neuron in $A\subset W$. Hence $S\le S_\pi\le\sum_{i\in A}r_i=\sum_jU_j$, since $A$ consists, for each type $j$ with $k_j>k'_j$, of the $k_j-k'_j$ neurons of type $j$ of smallest mass.
\end{proof}

\begin{proposition}[Lower bound]\label{prop:lower}
Let $Q_t$ be the number of neurons of $W$ and $W'$ together (there are $2m$) with mass below $t$. Then for every permutation $\pi$, $S_\pi$ is at least the sum of the $n$ smallest of the $2m$ masses, and for every $t>0$
\[
 S\ge t\,(n-Q_t).
\]
\end{proposition}
\begin{proof}
Let $\pi$ be a permutation and $D$ the set of pairs $i$ of different type, $\tau_i\ne u_{\pi(i)}$. For a type $j$, the pairs of equal type $j$ use distinct neurons of type $j$ in $W$ and in $W'$, so there are at most $\min(k_j,k'_j)$ of them. Hence the number of pairs of equal type is at most $\sum_j\min(k_j,k'_j)=m-\sum_j(k_j-k'_j)^+=m-n$, and $|D|\ge n$. For $i\in D$ let $c(i)$ be the one of the two neurons of the pair $i$ that has the smaller mass, so that $\min(r_i,s_{\pi(i)})$ is the mass of $c(i)$. Distinct pairs have no neuron in common, so the neurons $c(i)$, $i\in D$, are $|D|\ge n$ distinct neurons among the $2m$ neurons of the two minima, and $S_\pi=\sum_{i\in D}\mathrm{mass}(c(i))$ is a sum of $|D|$ of the $2m$ masses, taken from distinct neurons. All masses are nonnegative, so $S_\pi$ is at least the sum of the $n$ smallest of the $2m$ masses.

Now fix $t>0$. Among the $n$ smallest masses at most $Q_t$ are below $t$, and the other at least $n-Q_t$ are at least $t$. So their sum is at least $t\,(n-Q_t)$ if $n\ge Q_t$, and it is at least $0>t(n-Q_t)$ if $n<Q_t$. This holds for every $\pi$, hence for the minimum $S$.
\end{proof}

\section{Proof of Theorem~\ref{thm:rate}}\label{sec:rate}

Throughout this section $W,W'$ are independent random minima with the distribution of Section~\ref{sec:setting}. There are no zero neurons and every type occurs, so the results of Section~\ref{sec:assign} apply. Let $\kappa=m/M\ge1$, $N=m-M$ and $p=1/M\le\frac12$. The proof has three parts: moments of the counts (Section~\ref{sub:counts}), facts on the simplex and on exponential variables (Section~\ref{sub:simplex}), and the two bounds for $\E S^2$ and $\E S$ (Sections~\ref{sub:up} and~\ref{sub:low}), which are combined with Theorem~\ref{thm:two} in Section~\ref{sub:conc}.

\subsection{Moments of the counts}\label{sub:counts}

\begin{lemma}[Fourth moment of a sum]\label{lem:fourth}
Let $Y_1,\dots,Y_N$ be independent with $\E Y_t=0$ and $|Y_t|\le1$. Then $\E(\sum_tY_t)^4\le\sum_t\E Y_t^2+3(\sum_t\E Y_t^2)^2$.
\end{lemma}
\begin{proof}
Expand $(\sum_tY_t)^4=\sum_{t_1,t_2,t_3,t_4}Y_{t_1}Y_{t_2}Y_{t_3}Y_{t_4}$. If some index occurs exactly once among $t_1,\dots,t_4$, the expectation of the term is $0$, by independence and $\E Y_t=0$. The remaining terms have either one index four times, with total $\sum_t\E Y_t^4\le\sum_t\E Y_t^2$ because $|Y_t|\le1$, or two different indices $s<t$ twice each. For each pair $s<t$ there are $\binom42=6$ such terms, each with expectation $\E Y_s^2\,\E Y_t^2$, and $6\sum_{s<t}\E Y_s^2\E Y_t^2=3\sum_{s\ne t}\E Y_s^2\E Y_t^2\le3(\sum_t\E Y_t^2)^2$.
\end{proof}

\begin{lemma}[Counts]\label{lem:counts}
Fix a type $j$, and let $k=k_j$, $k'=k'_j$ and $X=k-k'$. With $v=\E X^2$:
\begin{enumerate}
\item[(a)] one has $\E k=\kappa$ and $\E k^2\le\tfrac32\kappa^2$;
\item[(b)] one has $\E(k-\kappa)^4\le4\kappa^2$;
\item[(c)] one has $v=2Np(1-p)$, $\E X=0$, and $\E X^4\le v+3v^2\le14\kappa^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\xi_t=\ind_{\{\text{the $t$-th of the $N$ extra neurons has type }j\}}$ for $t\le N$; these are independent Bernoulli variables with parameter $p$, and $k=1+\sum_t\xi_t$. Let $\xi'_t$ be the same for $W'$, independent of the $\xi_t$, so that $k'=1+\sum_t\xi'_t$.

(a) $\E k=1+Np=\kappa$. Also $\mathrm{Var}\,k=Np(1-p)\le Np=\kappa-1$, so $\E k^2\le\kappa-1+\kappa^2\le\frac32\kappa^2$, where the last step is $\frac12\kappa^2-\kappa+1=\frac12(\kappa-1)^2+\frac12\ge0$.

(b) Apply Lemma~\ref{lem:fourth} to $Y_t=\xi_t-p$, which are independent with mean $0$ and $|Y_t|\le1$, with $\E Y_t^2=p(1-p)$: $\E(k-\kappa)^4\le Np(1-p)+3(Np(1-p))^2\le(\kappa-1)+3(\kappa-1)^2\le\kappa+3\kappa^2\le4\kappa^2$, using $\kappa\ge1$.

(c) $X=\sum_tY_t$ with $Y_t=\xi_t-\xi'_t\in\{-1,0,1\}$. The $Y_t$ are independent, and $\E Y_t=0$ because $\xi_t$ and $\xi'_t$ have the same law. Further $\E Y_t^2=\P(\xi_t\ne\xi'_t)=2p(1-p)$, so $v=2Np(1-p)\le2(\kappa-1)\le2\kappa$. Lemma~\ref{lem:fourth} gives $\E X^4\le v+3v^2\le2\kappa+12\kappa^2\le14\kappa^2$, where $2\kappa\le2\kappa^2$ since $\kappa\ge1$.
\end{proof}

\subsection{The simplex and exponential variables}\label{sub:simplex}
Let $\Delta_k=\{y\in[0,\infty)^k:\sum_iy_i=1\}$ with the uniform distribution, that is, the normalized Lebesgue measure in the coordinates $(y_1,\dots,y_{k-1})$ of the set $D_k=\{y'\in(0,\infty)^{k-1}:\sum y'_i<1\}$ (for $k=1$ the simplex is the single point $1$).

\begin{lemma}[Exponential representation]\label{lem:simplex}
Let $Z_1,\dots,Z_k$ be independent standard exponential variables and $\Gamma=\sum_iZ_i$. Then $y=(Z_i/\Gamma)_{i\le k}$ is uniform on $\Delta_k$ and independent of $\Gamma$, and $\E\Gamma^2=k(k+1)$.
\end{lemma}
\begin{proof}
For $k=1$ we have $y=Z_1/Z_1=1$, which is independent of $\Gamma$. Let $k\ge2$. The map $\Phi(s,y')=(sy'_1,\dots,sy'_{k-1},s(1-\sum_{i<k}y'_i))$ is a bijection from $(0,\infty)\times D_k$ onto $(0,\infty)^k$, with inverse $z\mapsto(\sum_iz_i,(z_i/\sum_lz_l)_{i<k})$. Its Jacobian matrix has the first column $(y'_1,\dots,y'_{k-1},1-\sum_{i<k}y'_i)^T$ and, for $i<k$, the column $s(e_i-e_k)$. Adding the first $k-1$ rows to the last row turns the last row into $(1,0,\dots,0)$, and the rows $1,\dots,k-1$ of the columns $2,\dots,k$ form the matrix $s\,I_{k-1}$. Expanding along the last row gives $|\det D\Phi|=s^{k-1}$. The vector $(Z_i)$ has the density $e^{-\sum z_i}$ on $(0,\infty)^k$, so $(\Gamma,y'_1,\dots,y'_{k-1})=\Phi^{-1}(Z)$ has the density $e^{-s}s^{k-1}$ on $(0,\infty)\times D_k$. This is a product of a function of $s$ and a constant in $y'$. So $\Gamma$ and $y'$ are independent, and $y'$ is uniform on $D_k$. Finally $\Gamma$ is a sum of $k$ independent variables with mean $1$ and variance $1$, so $\E\Gamma=k$, $\mathrm{Var}\,\Gamma=k$ and $\E\Gamma^2=k+k^2$.
\end{proof}

\begin{lemma}[Spacings]\label{lem:spacings}
Let $Z_1,\dots,Z_k$ be independent standard exponential variables with order statistics $Z_{(1)}<\dots<Z_{(k)}$ (ties have probability $0$), and $D_i=Z_{(i)}-Z_{(i-1)}$ with $Z_{(0)}=0$. Then $D_1,\dots,D_k$ are independent and $D_i$ is exponential with mean $1/(k-i+1)$.
\end{lemma}
\begin{proof}
The vector $(Z_{(1)},\dots,Z_{(k)})$ has the density $k!\,e^{-\sum_ix_i}$ on $\{0<x_1<\dots<x_k\}$: there are $k!$ orderings of the variables, each with the region and density $e^{-\sum_i x_i}$. The map $x\mapsto(D_i)_i$ is linear with a triangular matrix with ones on the diagonal, so it preserves volume, and it maps $\{0<x_1<\dots<x_k\}$ onto $(0,\infty)^k$. Since $x_i=D_1+\dots+D_i$, $\sum_ix_i=\sum_i(k-i+1)D_i$. The density of $(D_i)$ is therefore $k!\prod_ie^{-(k-i+1)D_i}=\prod_i(k-i+1)e^{-(k-i+1)D_i}$ (because $k!=\prod_i(k-i+1)$), a product of exponential densities with rates $k-i+1$.
\end{proof}

\begin{lemma}[A coordinate of the simplex]\label{lem:coord}
If $y$ is uniform on $\Delta_k$ and $0\le t<1$, then $\P(y_1>t)=(1-t)^{k-1}$. Hence $\P(y_1<t)\le kt$ for $0<t<1$.
\end{lemma}
\begin{proof}
For $k=1$ we have $y_1=1>t$, and the claim is $1=(1-t)^0$. Let $k\ge2$. In the coordinates $y'=(y_1,\dots,y_{k-1})$ the set $\{y'\in D_k:y_1>t\}$ is the image of $D_k$ under the affine map $y'\mapsto(t+(1-t)y_1,(1-t)y_2,\dots,(1-t)y_{k-1})$: the image consists of the points with $y_1>t$, $y_i>0$ for $i\ge2$ and $\sum_{i<k}y_i=t+(1-t)\sum_{i<k}y'_i<1$, and conversely every such point is attained. The map has determinant $(1-t)^{k-1}$, so the measure of the set is $(1-t)^{k-1}$ times that of $D_k$. Finally $\P(y_1<t)\le1-\P(y_1>t)=1-(1-t)^{k-1}\le(k-1)t\le kt$ by Bernoulli's inequality.
\end{proof}

\begin{lemma}[The smallest masses of a type]\label{lem:smallest}
Let $y$ be uniform on $\Delta_k$, $u\in\{0,1,\dots,k\}$, and $U$ the sum of the $u$ smallest coordinates of $y$. Then $\E U^2\le16\,(u/k)^4$.
\end{lemma}
\begin{proof}
If $u=0$, then $U=0$. If $u>k/2$, then $U\le\sum_iy_i=1<16(u/k)^4$ since $(u/k)^4>1/16$. Let $1\le u\le k/2$. By Lemma~\ref{lem:simplex} we may take $y=(Z_i/\Gamma)_i$ with $\Gamma$ independent of $y$. Dividing by $\Gamma>0$ keeps the order, so $U=V/\Gamma$ with $V=Z_{(1)}+\dots+Z_{(u)}$. Since $V=\Gamma U$ with $\Gamma$ independent of $U$, $\E V^2=\E\Gamma^2\,\E U^2=k(k+1)\,\E U^2$.

We have $V\le uZ_{(u)}$, and $Z_{(u)}=D_1+\dots+D_u$ is, by Lemma~\ref{lem:spacings}, a sum of independent exponential variables with means $a_i=1/(k-i+1)\le1/(k-u+1)<2/k$ (for $u\le k/2$, $k-u+1>k/2$) and variances $a_i^2$. Hence $\E Z_{(u)}^2=\sum_ia_i^2+(\sum_ia_i)^2\le u(2/k)^2+u^2(2/k)^2=4u(u+1)/k^2\le8u^2/k^2$, using $u+1\le2u$. So $\E V^2\le u^2\cdot8u^2/k^2=8u^4/k^2$ and
\[
 \E U^2=\frac{\E V^2}{k(k+1)}\le\frac{8u^4}{k^3(k+1)}\le8\Big(\frac uk\Big)^4\le16\Big(\frac uk\Big)^4 .\qedhere
\]
\end{proof}

\subsection{The upper bound}\label{sub:up}

\begin{proposition}\label{prop:EU}
For every type $j$, with $U_j$ as in Proposition~\ref{prop:upper}, $\E U_j^2\le4608/\kappa^2$. Consequently $\E S^2\le4608\,M^2/\kappa^2$.
\end{proposition}
\begin{proof}
Fix $j$ and write $k=k_j$, $k'=k'_j$, $X=k-k'$ and $u=(k-k')^+$, so that $u\le|X|$ and $u\le k-1<k$ because $k'\ge1$. Given the counts of both minima, the masses of the type $j$ in $W$ are uniform on $\Delta_k$, and $U_j$ is the sum of their $u$ smallest. By Lemma~\ref{lem:smallest}, $\E[U_j^2\mid k,k']\le16(u/k)^4$, so $\E U_j^2\le16\,\E(u/k)^4$. We split according to the size of $k$.

On $\{k\ge\kappa/2\}$: $u/k\le2|X|/\kappa$, so $(u/k)^4\le16X^4/\kappa^4$, and by Lemma~\ref{lem:counts}(c) the expectation of this is at most $16\cdot14\kappa^2/\kappa^4=224/\kappa^2$.

On $\{k<\kappa/2\}$: $(u/k)^4\le1$, and $k<\kappa/2$ implies $|k-\kappa|>\kappa/2$, so by Markov's inequality for the fourth power and Lemma~\ref{lem:counts}(b), $\P(k<\kappa/2)\le\E(k-\kappa)^4/(\kappa/2)^4\le16\cdot4\kappa^2/\kappa^4=64/\kappa^2$.

Together $\E(u/k)^4\le288/\kappa^2$ and $\E U_j^2\le16\cdot288/\kappa^2=4608/\kappa^2$. By Proposition~\ref{prop:upper} and the Cauchy-Schwarz inequality, $S^2\le(\sum_jU_j)^2\le M\sum_jU_j^2$, so $\E S^2\le M\cdot M\cdot4608/\kappa^2$.
\end{proof}

\subsection{The lower bound}\label{sub:low}

\begin{proposition}\label{prop:ES}
If $\kappa\ge2$, that is $m\ge2M$, then $\E S\ge M/(432\,\kappa)$.
\end{proposition}
\begin{proof}
\emph{Step 1: the number of mismatched pairs.} With $X=k_j-k'_j$ and $v=\E X^2=2Np(1-p)$ we have $v\ge Np=\kappa-1\ge\kappa/2\ge1$, because $p\le\frac12$ and $\kappa\ge2$. By Lemma~\ref{lem:counts}(c) and $v\le v^2$, $\E X^4\le v+3v^2\le4v^2$. Lemma~\ref{lem:holder} gives $\E|X|\ge v^{3/2}(\E X^4)^{-1/2}\ge v^{3/2}/(2v)=\sqrt v/2\ge\sqrt{\kappa/8}$. The law of $X$ does not depend on $j$, so $\E n=\tfrac M2\E|X|\ge\tfrac M2\sqrt{\kappa/8}\ge M\sqrt\kappa/6$, because $2\sqrt8<6$.

\emph{Step 2: the number of small masses.} Let $0<t<1$. A neuron of type $j$ in $W$ has, given $k_j=k$, a mass with the law of a coordinate of a uniform point of $\Delta_k$, by symmetry of the coordinates. By Lemma~\ref{lem:coord} it is below $t$ with probability at most $kt$. So the expected number of neurons of type $j$ in $W$ with mass below $t$ is at most $\E[k_j\cdot k_jt]=t\,\E k_j^2\le\frac32t\kappa^2$ by Lemma~\ref{lem:counts}(a). Summing over the $M$ types and the two minima, $\E Q_t\le2M\cdot\frac32t\kappa^2=3Mt\kappa^2$.

\emph{Step 3.} Take $t=\kappa^{-3/2}/36<1$. Then $\E Q_t\le3M\kappa^2\kappa^{-3/2}/36=M\sqrt\kappa/12$. By Proposition~\ref{prop:lower}, $S\ge t(n-Q_t)$ pointwise, and taking expectations,
\[
 \E S\ge t\big(\E n-\E Q_t\big)\ge t\Big(\frac{M\sqrt\kappa}6-\frac{M\sqrt\kappa}{12}\Big)=\frac{\kappa^{-3/2}}{36}\cdot\frac{M\sqrt\kappa}{12}=\frac{M}{432\,\kappa}.\qedhere
\]
\end{proof}

\subsection{Conclusion}\label{sub:conc}
For fixed types, $S$ and $B$ are measurable functions of the masses: $S$ is a minimum over finitely many permutations of continuous functions, $L$ is continuous in the matrix, and the supremum over $\lambda$ in $B_\pi$ can be taken over the rational numbers in $[0,1]$. Also $0\le B\le0.41\,S^2/d$ and $S\le\sum_{i}r_i=M$, so all expectations are finite.

\emph{Upper bound.} By Theorem~\ref{thm:two}, $B\le0.41\,S^2/d$. With Proposition~\ref{prop:EU} and $L_0\ge M^2/(4\pi d)$ from Lemma~\ref{lem:L0},
\[
 \frac{\E B}{L_0}\le\frac{0.41\cdot4608\,M^2}{d\,\kappa^2}\cdot\frac{4\pi d}{M^2}=\frac{0.41\cdot4608\cdot4\pi}{\kappa^2}<\frac{23742}{\kappa^2}.
\]
This holds for every $m\ge M$. Thus $C=2.4\cdot10^4$ is admissible.

\emph{Lower bound.} Let $m\ge2M$. By Theorem~\ref{thm:two}, $B\ge0.0043\,S^2/d$, so by $\E S^2\ge(\E S)^2$ and Proposition~\ref{prop:ES}, $\E B\ge0.0043\,M^2/(432^2\kappa^2d)$. By Lemma~\ref{lem:L0}, $M^2/d\ge4L_0$. Hence
\[
 \frac{\E B}{L_0}\ge\frac{4\cdot0.0043}{432^2\,\kappa^2}>\frac{9\cdot10^{-8}}{\kappa^2},
\]
since $4\cdot0.0043/432^2=9.216\ldots\cdot10^{-8}$. Thus $c=9\cdot10^{-8}$ is admissible, and $c<C$. With $\kappa=m/M$ both bounds read as in Theorem~\ref{thm:rate}. For fixed $d$ and $M$ the scale $L_0$ is fixed, so $\E B$ is of order $m^{-2}$; since $B$ is the minimum over all permutations, no permutation has a smaller expected barrier up to the constant $c$. \qed

\section{Proof of Theorem~\ref{thm:large}}\label{sec:large}

Let $m\ge2M$, $h=\lfloor M/2\rfloor\ge1$, $e=\lfloor(m-M)/h\rfloor$ and $z=m-M-eh$, so that $0\le z<h$. Since $m-M\ge M\ge2h$, we have $e\ge2$.

\emph{The two minima.} In $W$ the types $1,\dots,h$ have $e+1$ neurons of mass $1/(e+1)$ each, and every other type $h+1,\dots,M$ has one neuron of mass $1$. In $W'$ the types $h+1,\dots,2h$ have $e+1$ neurons of mass $1/(e+1)$ each, and every other type (the types $1,\dots,h$ and $2h+1,\dots,M$) has one neuron of mass $1$. The remaining $z$ rows of each matrix are zero. The number of rows is $h(e+1)+(M-h)+z=M+eh+z=m$ in both. The masses of each type add up to $1$, so $W$ and $W'$ are minima. The counts of positive neurons per type are $k_j=e+1$ for $j\le h$ and $k_j=1$ otherwise, and $k'_j=e+1$ for $h<j\le2h$ and $k'_j=1$ otherwise. So $\min(k_j,k'_j)=1$ for every $j$. Every type occurs in both minima.

\emph{The assignment value.} Let $\pi$ be any permutation. The $m$ pairs fall into three kinds.
\begin{enumerate}
\item Pairs in which one of the two neurons is a zero neuron. Both $W$ and $W'$ have $z$ zero neurons, and every neuron lies in exactly one pair, so there are at most $2z$ such pairs.
\item Pairs of two positive neurons of equal type. For each type $j$ the neurons of type $j$ in such pairs are distinct neurons of $W$ and distinct neurons of $W'$, so there are at most $\min(k_j,k'_j)=1$ such pairs of type $j$, and at most $M$ in total.
\item All other pairs: two positive neurons of different types.
\end{enumerate}
The number of pairs of the third kind is at least $m-2z-M=eh+z-2z=eh-z>eh-h=(e-1)h$, because $z<h$. A positive neuron has mass $1/(e+1)$ or $1$, so every pair of the third kind contributes at least $1/(e+1)$ to $S_\pi$. Hence
\[
 S_\pi\ge\frac{(e-1)h}{e+1}=\Big(1-\frac2{e+1}\Big)h\ge\frac h3\ge\frac M9 .
\]
The step to $h/3$ uses $e\ge2$, and the last step uses $h\ge M/3$: for $M=2$ we have $h=1\ge2/3$, and for $M\ge3$, $h\ge(M-1)/2\ge M/3$. This holds for every $\pi$, so $S\ge M/9$.

\emph{Conclusion.} By Theorem~\ref{thm:two} and Lemma~\ref{lem:L0}, $B\ge0.0043\,S^2/d\ge0.0043\,M^2/(81\,d)\ge\frac{4\cdot0.0043}{81}L_0>0.0002\,L_0$, since $M^2/d\ge4L_0$ and $4\cdot0.0043/81=2.12\ldots\cdot10^{-4}$. So $c'=0.0002$ is admissible. \qed

\section{Formal verification}\label{sec:lean}

All three theorems are proved in Lean~4 in the library \texttt{PermBarrier} (folder \texttt{lean/} of~\cite{laif}), with the standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and without unproved hypotheses: the statements carry only the conditions on $M$, $d$ and $m$. The constants of the formal statements are weaker than those of this paper and are given here.
\begin{itemize}
\item \texttt{PermBarrier/Defs.lean} defines the uniform distribution on the sphere, the networks, the loss, the barrier as a supremum over the segment, and the assignment cost. A \texttt{Student} is a weight matrix of the form of Section~\ref{sec:setting}, given by the type and the mass of each neuron; a zero neuron has mass $0$.
\item \texttt{loss\_student} and \texttt{loss\_nonneg}: every \texttt{Student} has loss $0$ and no weight matrix has a smaller loss, so the students are global minima.
\item \texttt{barrier\_bounds}: Theorem~\ref{thm:two} with the constants $1/1000$ and $1$ in place of $0.0043$ and $0.41$, for any two students and every permutation.
\item \texttt{exists\_large\_barrier}: Theorem~\ref{thm:large} with $c'=1/100000$ in place of $0.0002$, for $m\ge2M$. \texttt{loss\_zero\_pos} shows that the loss of the zero network is positive, so the bound has content.
\item \texttt{expected\_barrier\_rate} (\texttt{PermBarrier/Rate.lean}): Theorem~\ref{thm:rate} with unspecified absolute constants, for $m=M+N$: the lower bound for $N\ge M$ and the upper bound for all $N\ge0$. The distribution is given explicitly: $M$ neurons cover all types, the types of the other $N$ neurons are independent and uniform, and the masses of each type are independent standard exponential variables divided by their sum. \texttt{integrable\_minBarrier} shows that the expectation is that of an integrable function.
\item \texttt{cost\_lower} and \texttt{exists\_perm\_cost\_le}: the two bounds on $S$ of Section~\ref{sec:assign}. The files \texttt{ExpLemmas.lean} and \texttt{Counts.lean} contain the moment bounds for the masses and for the numbers of neurons per type.
\end{itemize}
Not formalized are: that every global minimum has the form of a \texttt{Student} (Lemma~2 of \cite{zlw}), the sharper constants of Theorems~\ref{thm:two} and~\ref{thm:large}, and the statement that the assignment problem is solvable in polynomial time. The library uses Lean v4.36.0-rc1 and the Mathlib revision \texttt{d875a8de5222f62cf1c2fafc7984588adadc990a} (\texttt{lean/lake-manifest.json}).%

\section{Numerical check}\label{sec:num}

The script \texttt{sim/barrier\_rate.py} of~\cite{laif} uses numpy and scipy, a fixed seed, and assertions. It computes the loss in closed form from the expectation $\E\,\relu(u\cdot x)\relu(v\cdot x)$ for $x$ uniform on the sphere (the arc-cosine kernel), so that no sampling of inputs is needed. With $d=M$ and $M\in\{4,8,16\}$ it does the following.
\begin{itemize}
\item It draws $450$ pairs of random minima ($30$ pairs for each of the $15$ combinations of $M$ and $m/M\in\{2,4,8,16,32\}$) from the distribution of Section~\ref{sec:setting}. For each pair it computes $S_\pi$ for the permutation that minimizes it, found with the solver for the linear assignment problem, and for a random permutation, together with the barrier for each of these permutations, and asserts $0.0043\le B_\pi d/S_\pi^2\le0.41$ whenever $S_\pi>10^{-9}$ and that the barrier is below $10^{-9}$ when $S_\pi$ is below $10^{-9}$.
\item It asserts the two bounds of Section~\ref{sec:assign}: $S$ is at least the sum of the $n$ smallest of the $2m$ masses, and at most $\sum_jU_j$.
\item It prints the averages of $S\,m/M^2$ and of the relative barrier $B_\pi/L_0$ multiplied by $(m/M)^2$ for each combination.
\item It builds the family of Section~\ref{sec:large} for $m/M\in\{2,8,32\}$ (with $z=0$) and asserts the bound $S\ge h(e-1)/(e+1)$.
\end{itemize}
The supremum over $\lambda$ is taken on a grid of $11$ equally spaced points that contains $\lambda=\tfrac12$. The maximum over the grid is at most $B_\pi$. A passing assertion of the lower bound therefore implies the lower bound for $B_\pi$, while the assertion of the upper bound is a check on the grid only.

\section{Scope and limits}\label{sec:limits}
\begin{itemize}
\item The input distribution, the orthonormal teacher directions and the output weights fixed to $1$ are those of \cite{zlw}. The distribution of the minima in Theorem~\ref{thm:rate} is Assumption 3 of \cite{zlw}, with the independence used in Appendices A.1 and B.1 there. The theorem covers this distribution and is not a statement about a training algorithm.
\item That there are no other global minima is Lemma 2 of \cite{zlw}, taken there from earlier work. The proofs use only that the matrices of Section~\ref{sec:setting} are global minima.
\item The constants of all three theorems are explicit in the proofs and far from sharp. The limit of $m^2\,\E B/L_0$, if it exists, is not determined, and neither is the exact value of $B$ from $S$: Theorem~\ref{thm:two} determines $B$ up to the factor $0.41/0.0043$.
\item Theorem~\ref{thm:large} shows that large barriers exist at every width $m\ge2M$. It does not say how common they are under any distribution other than that of Theorem~\ref{thm:rate}.
\item Theorem~\ref{thm:rate} is for $m\ge2M$ (lower bound) and $m\ge M$ (upper bound), and for the teacher $\sum_{j\le M}\relu(x_j)$ with $2\le M\le d$ only.
\item The Lean library does not contain the items listed in Section~\ref{sec:lean}. The numerical check of Section~\ref{sec:num} is a finite computation and does not replace the proofs.
\end{itemize}

\section*{Use of AI}
The results, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\end{document}